\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Hypercyclic translations on the solutions of differential equations with constant coefficients: an exact criterion for sequences and three growth rates},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\cB}{\mathcal B}
\newcommand{\cE}{\mathcal E}
\newcommand{\cS}{\mathcal S}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}

\title{Hypercyclic translations on the solutions of\\ differential equations with constant coefficients:\\ an exact criterion for sequences and three growth rates}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let \(P\) be a polynomial of positive degree in \(n\) variables and \(N_P\) the space of all \(u\in C^\infty(\RR^n)\) with \(P(D)u=0\). Petersson proved that for \(a\in\RR^n\setminus\{0\}\) the translation \(u\mapsto u(\,\cdot\,+a)\) is hypercyclic on \(N_P\), that is, some solution has translates \(u(\,\cdot\,+ma)\), \(m=1,2,\dots\), which are dense in \(N_P\), if and only if \(P\) has no divisor of the form \(\langle a,\zeta\rangle-c\) with \(c\in\CC\). We characterize all sequences \((a_m)\) of vectors for which the translates \(u(\,\cdot\,+a_m)\) of some solution are dense, also on convex open sets. This gives the condition on \(P\) that is needed in a result of Kalmes and Nie\ss. We show that every hypercyclic translation, and every hypercyclic convolution operator on \(N_P\), is also mixing, chaotic and frequently hypercyclic; for polynomials with multiple factors Petersson had left open whether these operators are chaotic. We also study how slowly such solutions can grow. For hypercyclic solutions there are three cases. If all irreducible factors of \(P\) are real polynomials, up to constant factors, with a simple real zero, as for the wave equation and Schr\"odinger's equation, then the growth can be arbitrarily slow if \(P\) has no multiple factors, and in general a fixed power of \(|x|\) is enough. If all factors have a real zero, but not all are of this kind, as for harmonic functions and for the heat equation, then the growth is faster than that of every polynomial, and every such growth is possible. If a factor has no real zero, then the growth is faster than \(e^{|x|^s}\) for all \(s<1\), and exponential growth is possible. Frequently hypercyclic solutions of the wave equation and of Schr\"odinger's equation can grow as slowly as \((\log|x|)^{1/2}\). For harmonic functions and for the heat equation they have at least exponential growth, and the type can be arbitrarily small. For hypoelliptic operators we characterize the translations for which frequently hypercyclic solutions must have at least exponential growth. For harmonic functions this answers a question of Blasco, Bonilla and Grosse-Erdmann.
\end{abstract}

\section{Introduction}

\subsection{Results}

Let \(P\) be a polynomial of positive degree in \(n\) variables with complex coefficients, and let \(D=-i\partial\). For an open set \(\Omega\subseteq\RR^n\) let \(N_P(\Omega)\) be the space of all \(u\in C^\infty(\Omega)\) with \(P(D)u=0\). It is a closed subspace of \(C^\infty(\Omega)\) and so a separable Fr\'echet space. If \(a\in\RR^n\) and \(\Omega+a\subseteq\Omega\), then the translation \(T_au=u(\,\cdot\,+a)\) is a continuous linear map of \(N_P(\Omega)\) into itself. We ask when there is a solution \(u\in N_P(\Omega)\) for which the translates \(T_{a_m}u\) for a given sequence \((a_m)\) are dense in \(N_P(\Omega)\). Birkhoff \cite{Bir29} proved this for entire functions, the solutions of \(\bar\partial u=0\) on \(\CC\), and \(a_m=ma\) with \(a\ne0\).

An obstruction is easy to see. If \(P(D)=D_1\), then the solutions do not depend on \(x_1\), and the translations in the direction of the first coordinate do not change them. Let \(\cB(P)\) be the set of all lines \(\RR b\) through \(0\), where \(b\in\RR^n\setminus\{0\}\) is a vector such that \(P\) is divisible by \(\langle b,\zeta\rangle-c\) for some \(c\in\CC\). This set is finite, and for \(n\ge2\) and most \(P\) it is empty.

\begin{theorem}\label{t:sequences}
Let \(\Omega\subseteq\RR^n\) be open, convex and not empty, and let \(a_1,a_2,\dots\in\RR^n\) be vectors with \(\Omega+a_m\subseteq\Omega\). The following statements are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a \(u\in N_P(\Omega)\) for which the functions \(u(\,\cdot\,+a_m)\), \(m\ge1\), are dense in \(N_P(\Omega)\).
\item For every number \(R\) there is an \(m\) with \(|a_m|>R\) and \(\dist(a_m,g)>R\) for all lines \(g\in\cB(P)\).
\end{enumerate}
In this case the set of all such \(u\) is a dense \(G_\delta\) set in \(N_P(\Omega)\).
\end{theorem}

For \(a_m=ma\) with a fixed \(a\ne0\) the condition (b) says that \(\RR a\notin\cB(P)\). For \(\Omega=\RR^n\) this case is a theorem of Petersson \cite[Theorem~3]{Pet08}. Here more is true. A continuous linear map \(T\) of a separable Fr\'echet space \(X\) into itself is called \emph{hypercyclic} if there is a \(u\in X\) for which the \(T^mu\), \(m\ge0\), are dense in \(X\), and then \(u\) is called a hypercyclic vector. It is called \emph{mixing} if for all nonempty open sets \(U,V\subseteq X\) we have \(T^mU\cap V\ne\varnothing\) for all large \(m\), \emph{chaotic} if it is hypercyclic and its periodic points are dense, and \emph{frequently hypercyclic} if there is a \(u\in X\) such that for every nonempty open set \(V\) the set of all \(m\) with \(T^mu\in V\) has positive lower density.

\begin{theorem}\label{t:dynamics}
Let \(\Omega\subseteq\RR^n\) be open, convex and not empty, and let \(a\in\RR^n\setminus\{0\}\) with \(\Omega+a\subseteq\Omega\). If \(P\) has a divisor \(\langle a,\zeta\rangle-c\) with \(c\in\CC\), then \(T_a\) is not hypercyclic on \(N_P(\Omega)\). Otherwise it is mixing, chaotic and frequently hypercyclic.
\end{theorem}

On \(\RR^n\) the same is true for all convolution operators.

\begin{theorem}\label{t:convolution}
Let \(\mu\in\cE'(\RR^n)\) and \(\Phi(\zeta)=\mu(e^{i\langle\,\cdot\,,\zeta\rangle})\), and let \(T\) be the operator \((Tu)(x)=\mu(u(x+\,\cdot\,))\) on \(N_P(\RR^n)\). If \(\Phi\) is constant on the set of the zeros of an irreducible factor of \(P\), then \(T\) is not hypercyclic. Otherwise it is mixing, chaotic and frequently hypercyclic.
\end{theorem}

The criterion for hypercyclicity is a theorem of Petersson \cite[Theorem~3]{Pet08}. Whether the operators are chaotic for polynomials \(P\) with multiple factors was left open there, for solutions that are entire functions on \(\CC^n\), see Section~\ref{s:known}. Our proof is also valid for them, with analytic functionals in place of \(\cE'(\RR^n)\).

Every divisor of a hypoelliptic polynomial is hypoelliptic, and for \(n\ge2\) the polynomial \(\langle b,\zeta\rangle-c\) with \(b\in\RR^n\setminus\{0\}\) is not hypoelliptic. So for hypoelliptic operators and \(n\ge2\) there is no condition on \(a\). For Schr\"odinger's equation, and for the wave equation in at least two space variables, \(P\) is irreducible, and there is no condition on \(a\) either: every translation in space and time is hypercyclic. For the wave equation \(\partial_t^2u=\partial_x^2u\) in one space variable the translation by \(a\) is hypercyclic if and only if \(a\) is not a multiple of \((1,1)\) or \((1,-1)\); the translations by \(m(1,1)\) do not change the solutions \(g(x-t)\).

The next theorem tells how slowly the hypercyclic vectors can grow. Here \(\Omega=\RR^n\), and \(\varphi\) is always a continuous function from \([0,\infty)\) to \((0,\infty)\). We say that an irreducible factor \(P_1\) of \(P\) is \emph{of real type} if it is a constant multiple of a polynomial with real coefficients that has a zero \(\xi\in\RR^n\) at which its gradient is not \(0\). It is the same to say that \(P_1\) is a constant multiple of a real polynomial that has positive and negative values on \(\RR^n\), because a real algebraic set of dimension at most \(n-2\) does not separate \(\RR^n\).

\begin{theorem}\label{t:growth}
Let \(a\in\RR^n\setminus\{0\}\), and suppose that \(P\) has no divisor \(\langle a,\zeta\rangle-c\) with \(c\in\CC\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that all irreducible factors of \(P\) are of real type, and let \(k\) be the largest multiplicity of such a factor. If \(\varphi(r)\to\infty\) for \(r\to\infty\), then there is a hypercyclic vector \(u\) of \(T_a\) with
\[
|u(x)|\le(1+|x|)^{k-1}\varphi(|x|)\qquad(x\in\RR^n) .
\]
\item Suppose that every irreducible factor of \(P\) has a zero in \(\RR^n\), but that not all are of real type. If \(\varphi(r)/r^M\to\infty\) for \(r\to\infty\) and all \(M\), then there is a hypercyclic vector \(u\) with \(|u(x)|\le\varphi(|x|)\) for all \(x\). But there is none with \(|u(x)|\le M(1+|x|)^M\) for some \(M\) and all \(x\).
\item Suppose that an irreducible factor of \(P\) has no zero in \(\RR^n\). Then there is a hypercyclic vector \(u\) with \(|u(x)|\le Me^{M|x|}\) for some \(M\) and all \(x\). But there is none with \(|u(x)|\le Me^{|x|^s}\) for some \(M\), some \(s\in(0,1)\) and all \(x\).
\end{enumerate}
\end{theorem}

For example, (a) with \(k=1\) applies to the wave equation, the equation of Klein and Gordon, Schr\"odinger's equation and \(\Delta u+u=0\). So there is a solution \(u\) of Schr\"odinger's equation in \(\RR\times\RR^d\) with \(|u(x)|\le\log\log(20+|x|)\) that comes at suitable times as close as we want, with all derivatives and on every compact set, to every smooth solution. Case (b) contains \(\bar\partial u=0\), the harmonic functions and the heat equation, and case (c) contains \(\Delta u-u=0\). In (a) one cannot replace \(\varphi\) by a constant if \(k=1\), because all translates of a bounded function are bounded by the same constant.

For some equations frequently hypercyclic vectors have to grow faster.

\begin{theorem}\label{t:frequent}
Let \(a\in\RR^n\setminus\{0\}\), and suppose that \(P\) has no divisor \(\langle a,\zeta\rangle-c\) with \(c\in\CC\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(C_0\ge0\) be a number such that every irreducible factor of \(P\) has a zero \(\zeta\) with \(|\im\zeta|\le C_0\) and \(\langle a,\zeta\rangle\in\RR\). For every \(\eps>0\) there is a frequently hypercyclic vector \(u\) of \(T_a\) with \(|u(x)|\le e^{(C_0+\eps)|x|}\) for all \(x\in\RR^n\).
\item Suppose that all irreducible factors of \(P\) are of real type, and let \(k\) be the largest multiplicity. Then there is a frequently hypercyclic vector \(u\) of \(T_a\) with
\[
|u(x)|\le(1+|x|)^{k-1}\bigl(\log(2+|x|)\bigr)^{1/2}\qquad(x\in\RR^n) .
\]
Suppose moreover that every irreducible factor either has degree one or has a zero \(\xi\in\RR^n\) at which its differential is not \(0\) and the hypersurface of its zeros in \(\RR^n\) has at least three principal curvatures that are not \(0\). If \(\varphi(r)\to\infty\) for \(r\to\infty\), then there is a frequently hypercyclic vector \(u\) of \(T_a\) with \(|u(x)|\le(1+|x|)^{k-1}\varphi(|x|)\) for all \(x\).
\item Suppose that there are an irreducible factor \(P_1\) of \(P\) and a finite set \(F\subset\RR\) with the following property: if \(\zeta_\nu\in\CC^n\) are zeros of \(P_1\) with \(\im\zeta_\nu\to0\), then the distance of \(\langle a,\zeta_\nu\rangle\) from \(F\) tends to \(0\). Then every frequently hypercyclic vector \(u\) of \(T_a\) satisfies
\[
\liminf_{r\to\infty}\,\frac1r\,\log\max_{|x|\le r}|u(x)|>0 .
\]
\item Suppose that for every irreducible factor of \(P\) the function \(\langle a,\,\cdot\,\rangle\) has infinitely many values on the set of its zeros in \(\RR^n\). If \(\varphi(r)/r^M\to\infty\) for \(r\to\infty\) and all \(M\), then there is a frequently hypercyclic vector \(u\) of \(T_a\) with \(|u(x)|\le\varphi(|x|)\) for all \(x\).
\end{enumerate}
\end{theorem}

In the cases (a) and (b) of Theorem~\ref{t:growth} we can take \(C_0=0\). The hypothesis of (c) is satisfied if \(P_1\) is hypoelliptic and \(\langle a,\,\cdot\,\rangle\) has only finitely many values on the zeros of \(P_1\) in \(\RR^n\), or if \(P_1\) is hypoelliptic and has no zeros in \(\RR^n\). For then \(|\im\zeta|\to\infty\) for \(|\zeta|\to\infty\) on the set of the zeros \cite[(11.1.4)]{HorII}, and so zeros \(\zeta_\nu\) with \(\im\zeta_\nu\to0\) are bounded and have limits in \(\RR^n\). Hence for hypoelliptic polynomials (c) and (d) cover all cases: all frequently hypercyclic solutions have at least exponential growth if and only if \(\langle a,\,\cdot\,\rangle\) has only finitely many values, or none, on the real zeros of some irreducible factor. For example, the real zeros that belong to the equation \(\partial_tu=\Delta u+u\) in \(\RR\times\RR^d\) are the points \((0,\xi)\) with \(|\xi|=1\). So (c) applies to the translations in time, and if \(d\ge2\), then (d) applies to all other translations. Hypoelliptic operators are not the only ones in (c): it also applies to the functions on \(\CC\times\RR\) that are holomorphic in the first variable, if \(a\in\CC\times\{0\}\).

Part (c) contains the harmonic functions, and also the heat equation with translations in all directions of space and time, because \(0\) is the only real zero. So for these equations frequently hypercyclic solutions have at least exponential growth, and the type can be arbitrarily small, while some hypercyclic solutions grow only a little faster than all polynomials. The second statement in (b) applies to the equations of Schr\"odinger and of Klein and Gordon in at least three space variables, to the wave equation in one or in at least four, and to \(\Delta u+u=0\) for \(n\ge4\). We do not know whether the factor \((\log(2+|x|))^{1/2}\) is necessary for some \(P\).

\subsection{What was known}\label{s:known}

For one translation and \(\Omega=\RR^n\) the criterion in Theorem~\ref{t:dynamics} is due to Petersson: by \cite[Theorem~3]{Pet08} a convolution operator \(\Phi(D)\) is hypercyclic on \(N_P(\RR^n)\) if and only if for no irreducible factor of \(P\) the function \(\Phi\) is constant on the set of its zeros; translations are the case \(\Phi(\zeta)=e^{i\langle a,\zeta\rangle}\). For convex sets \(\Omega\) the sufficiency follows, because the restrictions of the functions in \(N_P(\RR^n)\) are dense in \(N_P(\Omega)\). The same criterion holds for solutions that are entire functions on \(\CC^n\) \cite[Theorem~1]{Pet08}, and there the operators are also chaotic if \(P\) has no multiple factors \cite[Theorem~4]{Pet08}. Whether this is so in general was left open \cite[p.~920]{Pet08}. Theorem~\ref{t:convolution} gives the answer: multiple factors do no harm.

Dzagnidze \cite{Dza69} extended Birkhoff's theorem to harmonic functions, and Calder\'on-Moreno and M\"uller \cite{CaMu04} to solutions of elliptic equations; we know these two papers only from \cite{KaNi10} and \cite{Kal19}. For entire functions translations are also chaotic by a theorem of Godefroy and Shapiro \cite{GoSh91}, and for entire and for harmonic functions they are frequently hypercyclic, see Blasco, Bonilla and Grosse-Erdmann \cite[Theorems~3.1 and~5.1]{BBGE10}. For the heat equation in one space variable Herzog \cite{Her97} (we know the abstract) found a solution \(u\) for which the functions \(u(m,\,\cdot\,)\), \(m=1,2,\dots\), are dense in \(C[\alpha,\beta]\); Gauthier and Tarkhanov \cite[Theorem~6.5]{GaTa08} have a solution whose translates are dense in the space of all solutions. For elliptic \(P\), \(n\ge2\) and open sets \(\Omega\) that are homeomorphic to \(\RR^n\) Kalmes \cite[Theorem~6.2]{Kal19} characterized the weighted composition operators on \(N_P(\Omega)\) that are weakly mixing or mixing, which contains Theorem~\ref{t:dynamics} for elliptic operators except for the last two properties.

Kalmes and Nie\ss\ \cite{KaNi10} studied general operators \(P(D)\) and sequences of diffeomorphisms \(f_m\) of \(\Omega\) in place of translations; we have read their paper in the preprint version. Their Theorems~4.4 and~5.1 give sufficient conditions in terms of approximation. Corollaries~4.6 and~5.2 derive from them, for sets \(\Omega\) with convex components, that it is enough if the sequence runs away, that is, if for every compact set \(K\subset\Omega\) there is an \(m\) with \(f_m(K)\cap K=\varnothing\). Here a condition on \(P\) has to be added, as the example \(P(D)=D_1\), \(f_m(x)=x+me_1\) shows, or the wave equation in one space variable with the translations by \(m(1,1)\). (The same is true for Corollary~9(ii) in \cite{KaNiRa12}. For elliptic operators in at least two variables the corollaries hold as they stand.) The place in the proof is Proposition~4.3(ii): its hypothesis on each of two disjoint open sets \(\Omega_1\), \(\Omega_2\) does not exclude a distribution \(u\) with compact support for which \(\supp P(-D)u\subseteq\Omega_1\cup\Omega_2\) and \(\supp u\) connects the two sets. For translations Theorem~\ref{t:sequences} gives the condition that is necessary and sufficient. In Example~4.7 of \cite{KaNi10}, on the heat equation and the wave equation in a cylinder \(B\times\RR\) and on motions of the form \((x',t)\mapsto(A_mx',t+b_m)\) with orthogonal matrices \(A_m\), the set \(\cB(P)\) does not contain the \(t\)-axis, and the result is right (see Remark~\ref{r:motions}).

On growth: for entire functions every growth that is faster than that of all polynomials is possible for a hypercyclic vector. This is due to Duyos-Ruiz \cite{Duy83}, and Chan and Shapiro \cite{ChSh91} gave another proof. For harmonic functions it was proved by G\'omez-Collado, Mart\'\i nez-Gim\'enez, Peris and Rodenas \cite{GMPR10}, after Armitage had a weaker result and had asked the question \cite{Arm05}; we know \cite{Arm05}, \cite{ChSh91} and \cite{Duy83} only from \cite{BBGE10} and \cite{GMPR10}. These are cases of Theorem~\ref{t:growth}(b). We use the same idea as \cite{GMPR10}: on the harmonic polynomials the translation is the exponential of the derivative \(\langle a,\partial\rangle\), and this derivative acts like a backward shift. In \cite{GMPR10} this is transferred to a Banach space of harmonic functions, and then a theorem of Desch, Schappacher and Webb \cite{DSW97} is used. We show that the derivative acts in this way for every \(P\) (Lemma~\ref{l:surjective}), and in place of the theorem in \cite{DSW97} we use a lemma on nilpotent operators (Lemma~\ref{l:correct}) that is known in linear dynamics, see Shkarin \cite[Lemmas~2.1 and~2.11]{Shk08}.

Blasco, Bonilla and Grosse-Erdmann proved that an entire function on \(\CC\) that is frequently hypercyclic for a translation has at least exponential growth, and that the type can be arbitrarily small \cite[Theorem~3.1]{BBGE10}. They asked for the corresponding result for harmonic functions \cite[p.~58]{BBGE10}, and Theorem~\ref{t:frequent} gives the answer. Another question in that paper, on the operators \(\partial/\partial x_k\) on harmonic functions, was answered by Gilmore, Saksman and Tylli \cite{GST19}. Gaussian measures, which we use for Theorem~\ref{t:frequent}(b), are a known tool for frequent hypercyclicity, see Bayart and Grivaux \cite{BaGr06} and, for convolution operators on entire functions, Muro, Pinasco and Savransky \cite{MPS14}. The lower bounds for the growth are related to theorems of Liouville's type. If \(P_1\) has no zeros in \(\RR^n\), then the only solution of \(P_1(D)w=0\) with \(|w(x)|\le Me^{|x|^s}\) for some \(s\in(0,1)\) is \(0\), by a theorem of Berger, Schilling, Shargorodsky and Sharia \cite[Corollary~4.4]{BSSS24}, which also allows other functions in place of \(|x|^s\) and other Fourier multipliers in place of \(P_1\). This contains the lower bound in Theorem~\ref{t:growth}(c); we give a short proof. If \(P_1\) is hypoelliptic and \(0\) is its only zero in \(\RR^n\), then by a theorem of Kaneko \cite{Kan00} the solutions that grow, with their derivatives, more slowly than every exponential are entire functions that grow in this way on \(\CC^n\), see \cite[Section~5]{BSSS24}, from which we know the paper \cite{Kan00}. For Theorem~\ref{t:frequent}(c) we prove a local form of such a statement. We have found no source for Theorem~\ref{t:sequences}, for the last two properties in Theorems~\ref{t:dynamics} and~\ref{t:convolution} in this generality, and for the other statements on growth.

\subsection{The ideas}

If \(P=(\langle a,\zeta\rangle-c)\,Q\) and \(u\in N_P(\Omega)\), then \(w=Q(D)u\) satisfies \(w(x+a)=e^{ic}w(x)\). So \(u\mapsto(Q(D)u)(x_0)\) is an eigenvector of the transpose of \(T_a\), and a hypercyclic operator has no such eigenvector. Hence the condition in Theorem~\ref{t:dynamics} is necessary. For sequences we add an argument with compact sets and Baire's theorem. For the converse we need dense sets of solutions. Solutions of the form \(q(x)e^{i\langle x,\zeta\rangle}\) with a polynomial \(q\) are dense in \(N_P(\Omega)\), and by a theorem of Malgrange it is enough to take one frequency \(\zeta\) on the zero set of each irreducible factor. If this factor is not a polynomial in \(\langle a,\zeta\rangle\) alone, then there are such frequencies with \(\im\langle a,\zeta\rangle>0\), with \(\im\langle a,\zeta\rangle<0\) and with \(\im\langle a,\zeta\rangle=0\). The first two kinds give solutions that decay under \(T_a^m\) for \(m\to\infty\) and \(m\to-\infty\), which is the method of Godefroy and Shapiro \cite{GoSh91}. If we integrate over frequencies of the third kind, then we get solutions that decay rapidly in both directions, and this gives all properties in Theorem~\ref{t:dynamics} at once. For the growth we use a simple principle: we replace \(N_P\) by a smaller space of solutions with a weight at infinity, in which the same solutions are dense and on which the translation has the same property (Lemma~\ref{l:weight}). If the frequencies can be taken in \(\RR^n\), then the solutions are bounded by a power of \(|x|\), uniformly for all translates, and this gives (a) in Theorem~\ref{t:growth}. If the real zeros of a factor form a set of smaller dimension, or if there are none, then we take one frequency and work with polynomials, as in \cite{GMPR10}: the translation is the exponential of the nilpotent operator \(\langle a,\partial\rangle\), and a small system of linear equations shows how to correct a given solution by a small one in such a way that the \(m\)-th translate of the sum is close to a prescribed solution. The lower bound in Theorem~\ref{t:frequent}(c) has another reason. Under the hypothesis there, a solution that grows more slowly than every exponential is close on the line \(\RR a\) to sums \(\sum_ke^{ic_ks}\psi_k(s)\) with \(F=\{c_1,c_2,\dots\}\) and entire functions \(\psi_k\) of arbitrarily small exponential type. Such functions \(\psi_k\) are nearly constant on most intervals \([m-1,m+1]\) (Lemma~\ref{l:smalltype}). But a frequently hypercyclic solution comes close to every function \(e^{i\lambda s}\) on a set of such intervals with positive lower density.

\medskip
What is taken from the literature is credited at its place. Where the other results come from is told in Section~\ref{s:origin}.

\section{Dense sets of solutions}

Let \(P=\prod_{l=1}^rP_l^{k_l}\) with irreducible polynomials \(P_l\) of which no two are proportional, and let \(Z_l\subset\CC^n\) be the set of the zeros of \(P_l\). Let \(Z_l'\) be the set of all \(\zeta\in Z_l\) with \(dP_l(\zeta)\ne0\) and \(P_j(\zeta)\ne0\) for \(j\ne l\). The rest \(Z_l\setminus Z_l'\) is a proper algebraic subset of \(Z_l\). So \(Z_l'\) is a connected complex manifold that is dense in \(Z_l\), and it is not contained in the zero set of a polynomial that is not divisible by \(P_l\).

For \(\nu\in\cE'(\RR^n)\) let \(F_\nu(\zeta)=\nu(e^{i\langle\,\cdot\,,\zeta\rangle})\). This is an entire function.

\begin{lemma}\label{l:division}
Let \(\Omega\subseteq\RR^n\) be open and convex and \(\nu\in\cE'(\Omega)\). Suppose that for every \(l\) there is a point \(\zeta_l\in Z_l\) such that \(F_\nu/P\) is holomorphic near \(\zeta_l\). Then \(\nu\) vanishes on \(N_P(\Omega)\).
\end{lemma}

\begin{proof}
Since \(Z_l'\) is dense in \(Z_l\), there are points of \(Z_l'\) near which \(F_\nu/P\) is holomorphic. For \(\zeta\in Z_l'\) this means that \(F_\nu\) vanishes at least of the order \(k_l\) on \(Z_l'\) near \(\zeta\). By the identity theorem this is then true at all points of \(Z_l'\). So \(F_\nu/P\) is holomorphic outside of an algebraic set of codimension at least \(2\), and hence on \(\CC^n\). By \cite[Theorem~7.3.2]{HorI} there is a \(\mu\in\cE'(\RR^n)\) with \(\nu=P(-D)\mu\), and the convex hulls of \(\supp\mu\) and \(\supp\nu\) are equal. So \(\mu\in\cE'(\Omega)\), and \(\nu(u)=\mu(P(D)u)=0\) for \(u\in N_P(\Omega)\).
\end{proof}

\begin{lemma}\label{l:order}
Let \(\nu\in\cE'(\RR^n)\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(\zeta_0\in\CC^n\). If \(\nu\) vanishes on all solutions of \(P(D)u=0\) of the form \(u=q(x)e^{i\langle x,\zeta_0\rangle}\) with a polynomial \(q\), then \(F_\nu/P\) is holomorphic near \(\zeta_0\).
\item Let \(\zeta_0\in Z_l'\) and \(e\in\CC^n\) with \(\partial_eP_l(\zeta_0)\ne0\). If the functions \(\partial_e^jF_\nu\) with \(0\le j<k_l\) vanish on \(Z_l\) near \(\zeta_0\), then \(F_\nu/P\) is holomorphic near \(\zeta_0\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For polynomials \(q\) we have
\begin{equation}\label{e:conjugate}
P(D)\bigl(q\,e^{i\langle x,\zeta_0\rangle}\bigr)=e^{i\langle x,\zeta_0\rangle}\,P(\zeta_0+D)q,\qquad\nu(q\,e^{i\langle\,\cdot\,,\zeta_0\rangle})=\bigl(q(-i\partial)F_\nu\bigr)(\zeta_0) .
\end{equation}
For every linear form \(\Lambda\) on \(\CC[x]\) there is exactly one formal power series \(G\) at \(\zeta_0\) with \(\Lambda(q)=(q(-i\partial)G)(\zeta_0)\) for all \(q\). The form \(q\mapsto\nu(qe^{i\langle\,\cdot\,,\zeta_0\rangle})\) vanishes on the kernel of \(P(\zeta_0+D):\CC[x]\to\CC[x]\), and this map is surjective. So there is a formal power series \(G\) with
\[
(q(-i\partial)F_\nu)(\zeta_0)=\bigl((P(\zeta_0+D)q)(-i\partial)G\bigr)(\zeta_0)=\bigl(q(-i\partial)(PG)\bigr)(\zeta_0)
\]
for all \(q\). Hence \(F_\nu=PG\) as formal power series at \(\zeta_0\). By the division theorem of Weierstrass we can divide \(F_\nu\) by \(P\) near \(\zeta_0\) with a remainder, in suitable coordinates, both for convergent and for formal power series, and the result is unique. So \(G\) converges.

(b) We use \((\zeta,t)\mapsto\zeta+te\) with \(\zeta\in Z_l\) near \(\zeta_0\) and small \(t\in\CC\) as coordinates near \(\zeta_0\). By hypothesis \(F_\nu(\zeta+te)=O(t^{k_l})\), and \(P\) is \(t^{k_l}\) times a function without zeros.
\end{proof}

The two lemmas and the theorem of Hahn and Banach give a theorem of Malgrange \cite[p.~293]{Mal56}, who has the case \(A=\{0\}\):

\begin{proposition}\label{p:dense}
Let \(A\subseteq\CC^n\) be a set that contains a zero of \(P_l\) for every \(l\), and let \(\Omega\) be open and convex. The solutions of \(P(D)u=0\) of the form \(q(x)e^{i\langle x,\zeta\rangle}\) with polynomials \(q\) and \(\zeta\in A\) span a dense subspace of \(N_P(\Omega)\).
\end{proposition}

We also need the following remark on the zeros.

\begin{lemma}\label{l:values}
Let \(\theta\in\RR^n\setminus\{0\}\). If \(P_l\) is not of the form \(c'(\langle\theta,\zeta\rangle-c)\), then the function \(\zeta\mapsto\langle\theta,\zeta\rangle\) takes on \(Z_l'\) all values in \(\CC\) except for finitely many.
\end{lemma}

\begin{proof}
By a theorem of Chevalley the image of \(Z_l'\) is a constructible subset of \(\CC\). So it is finite or has a finite complement. If it is finite, then it is one point \(c\), because \(Z_l'\) is connected. Then \(\langle\theta,\zeta\rangle-c\) vanishes on \(Z_l\), and \(P_l\) divides this polynomial.
\end{proof}

\section{Sequences of translations}

\begin{proof}[Proof of Theorem~\textup{\ref{t:sequences}}, \textup{(b)} \(\Rightarrow\) \textup{(a)}]
We write \(T_m\) for the translation by \(a_m\). There is a subsequence of \((a_m)\) for which \(|a_m|\to\infty\), \(\dist(a_m,g)\to\infty\) for all \(g\in\cB(P)\), and \(a_m/|a_m|\to\theta\). In all limits for \(m\to\infty\) in this proof \(m\) runs through this subsequence. Let \(x'=x-\langle x,\theta\rangle\theta\).

We say that the index \(l\) is special if \(P_l=c'(\langle\theta,\zeta\rangle-c)\) with \(c',c\in\CC\). Then \(\RR\theta\in\cB(P)\). Let \(M_+\) be the span of the following functions in \(N_P(\RR^n)\):
\begin{enumerate}[label=\textup{(\roman*)}]
\item all solutions \(q(x)e^{i\langle x,\zeta\rangle}\) with polynomials \(q\) and \(\im\langle\theta,\zeta\rangle>0\),
\item for special \(l\), all functions \(e^{ic\langle x,\theta\rangle}\langle x,\theta\rangle^jg(x')\) with \(0\le j<k_l\) and \(g\in C_c^\infty(\theta^\perp)\).
\end{enumerate}
Let \(M_-\) be defined in the same way with \(\im\langle\theta,\zeta\rangle<0\). \emph{The restrictions of \(M_+\) and \(M_-\) to \(\Omega\) are dense in \(N_P(\Omega)\).} For if \(l\) is not special, then by Lemma~\ref{l:values} there are points \(\zeta\in Z_l\) with \(\im\langle\theta,\zeta\rangle>0\). If \(l\) is special, then we take a point \(\zeta\in Z_l'\). If \(u=qe^{i\langle x,\zeta\rangle}\) is a solution of \(P(D)u=0\), then \(P_l(D)^{k_l}u=0\), because \(P_j(\zeta+D)\) is a bijection of \(\CC[x]\) for \(j\ne l\), and so \(u=e^{ic\langle x,\theta\rangle}\sum_{j<k_l}\langle x,\theta\rangle^jg_j(x')\) with \(g_j\in C^\infty(\theta^\perp)\). If we multiply the \(g_j\) by cut-off functions, then we see that \(u\) is a limit of functions as in (ii). So the assertion follows from Proposition~\ref{p:dense}.

If \(f\in M_+\), then \(T_mf\to0\) in \(C^\infty(\RR^n)\). For functions as in (i) this is true, because \(|e^{i\langle a_m,\zeta\rangle}|=e^{-\im\langle a_m,\zeta\rangle}\) and \(\im\langle a_m,\zeta\rangle\ge\frac12|a_m|\im\langle\theta,\zeta\rangle\) for large \(m\). For a function \(f\) as in (ii) \(T_mf\) is \(0\) on every given compact set if \(m\) is large, because \(|a_m'|=\dist(a_m,\RR\theta)\to\infty\). In the same way \(f(\,\cdot\,-a_m)\to0\) for \(f\in M_-\).

Let \(U\) and \(V\) be open subsets of \(N_P(\Omega)\) that are not empty, and let \(f\in M_+\) and \(f'\in M_-\) be functions whose restrictions belong to \(U\) and \(V\). Let \(h_m=f+f'(\,\cdot\,-a_m)\). Then \(h_m\to f\) and \(T_mh_m=T_mf+f'\to f'\). So \(h_m\in U\) and \(T_mh_m\in V\) for large \(m\) in the subsequence. Hence for every such \(V\) the open set of all \(u\in N_P(\Omega)\) with \(T_mu\in V\) for some \(m\ge1\) is dense. The functions \(u\) in (a) are the common elements of these sets for all \(V\ne\varnothing\) in a countable base of the topology. By Baire's theorem they are dense.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{t:sequences}}, \textup{(a)} \(\Rightarrow\) \textup{(b)}]
Let \(u\) be as in (a), and suppose that there is a number \(R\) such that for every \(m\) we have \(|a_m|\le R\) or \(\dist(a_m,g)\le R\) for a line \(g\in\cB(P)\). We write \(T_m\) for the translation by \(a_m\). The space \(N_P(\Omega)\) is the union of the closures of finitely many sets \(\{T_mu:m\in I\}\), where \(I\) is either the set of all \(m\) with \(|a_m|\le R\) or, for one line \(g\in\cB(P)\), the set of all \(m\) with \(\dist(a_m,g)\le R\). If \(n=1\), then \(\cB(P)=\{\RR\}\), and we only take the second kind. One of these closures has an interior point.

Let \(C\) be the set of all \(a\in\RR^n\) with \(\Omega+a\subseteq\Omega\). This is a closed convex cone, and \(a\mapsto u(\,\cdot\,+a)\) is a continuous map from \(C\) to \(C^\infty(\Omega)\). So \(\{T_mu:|a_m|\le R\}\) is contained in a compact set. If \(n\ge2\), then \(P\) has infinitely many zeros, \(N_P(\Omega)\) has infinite dimension, and a compact set has no interior point in it.

It remains a line \(g=\RR b\in\cB(P)\), \(|b|=1\), and the set \(I\) of all \(m\) with \(\dist(a_m,g)\le R\). Let \(P=(\langle b,\zeta\rangle-c)\,Q\) and \(N_1=\{w\in C^\infty(\Omega):\langle b,D\rangle w=cw\}\). Since \(\Omega\) is convex, \(Q(D)C^\infty(\Omega)=C^\infty(\Omega)\) \cite[Theorem~10.6.2 and Corollary~10.6.8]{HorII}. So \(Q(D)\) maps \(N_P(\Omega)\) onto \(N_1\), and it is an open map between these spaces. Let \(w=Q(D)u\). Then \(w\ne0\), and the closure of the set of all \(T_mw\) with \(m\in I\) has an interior point in \(N_1\). We have \(w(x)=e^{ic\langle x,b\rangle}v(x')\), where \(x'\) is the orthogonal projection of \(x\) to \(b^\perp\) and \(v\) is a smooth function on the projection \(\Omega'\) of \(\Omega\). With \(\lambda_m=e^{ic\langle a_m,b\rangle}\)
\[
(T_mw)(x)=\lambda_m\,e^{ic\langle x,b\rangle}\,v(x'+a_m')\qquad(m\in I),\qquad|a_m'|\le R .
\]
If \(n=1\), then \(N_1\) has dimension \(1\), and the set of all numbers \(\lambda_m\) is contained in the curve \(\{e^{ics}:s\in\RR\}\), whose closure has no interior point in \(\CC\). Let \(n\ge2\). Let \(C'\) be the closed cone of all \(a'\in b^\perp\) with \(\Omega'+a'\subseteq\Omega'\), and let \(L\) be the compact set of all functions \(e^{ic\langle x,b\rangle}v(x'+a')\) on \(\Omega\) with \(a'\in C'\), \(|a'|\le R\). \emph{The closure of \(\{T_mw:m\in I\}\) is contained in \(\CC L=\{\lambda f:\lambda\in\CC,f\in L\}\).} For let \(T_{m_j}w\to f\) with \(m_j\in I\). We may assume that \(a_{m_j}'\to a'\in C'\). If \(v(\,\cdot\,+a')\) is not \(0\) on \(\Omega'\), then the numbers \(\lambda_{m_j}\) converge, and \(f\in\CC L\). If \(v=0\) on \(\Omega'+a'\), then for every compact set \(K\subset\Omega'\) we have \(K+a_{m_j}'\subset\Omega'+a'\) for large \(j\), and so \(f=0\). This proves the assertion. The set \(\CC L\) is a countable union of compact sets, and \(N_1\) is isomorphic to \(C^\infty(\Omega')\) and has infinite dimension. By Baire's theorem \(\CC L\) has no interior point. This is a contradiction.
\end{proof}

\begin{remark}\label{r:motions}
The proof of (b) \(\Rightarrow\) (a) is also valid for the maps \(f_m(x)=A_mx+a_m\) in place of the translations, if the \(A_m\) belong to a compact set of invertible matrices, \(f_m(\Omega)\subseteq\Omega\), and the polynomials \(P(A_m^{\mathsf T}\zeta)\) are constant multiples of \(P\), so that \(u\circ f_m\) is a solution if \(u\) is one. We take a subsequence with \(A_m\to A\) and use \(h_m=f+f'\circ f_m^{-1}\), where \(M_-\) is defined with the limit of the directions of \(A_m^{-1}a_m\) in place of \(\theta\). The matrices \(A_m\) permute the lines in \(\cB(P)\).
\end{remark}

\begin{remark}\label{r:mixing}
Let \(\Omega\) and \(a_m\) be as in Theorem~\ref{t:sequences}. \emph{If \(|a_m|\to\infty\) and \(\dist(a_m,g)\to\infty\) for all \(g\in\cB(P)\), then for all nonempty open sets \(U,V\subseteq N_P(\Omega)\) there is a number \(m_0\) with \(T_{a_m}U\cap V\ne\varnothing\) for \(m\ge m_0\), and conversely.} For suppose that the condition holds and that \(T_{a_m}U\cap V=\varnothing\) for infinitely many \(m\). Then there is a subsequence of these \(m\) as in the proof of (b) \(\Rightarrow\) (a), and this proof gives a contradiction. If the condition does not hold, then (b) is false for a subsequence of \((a_m)\). So no solution has dense translates along this subsequence, and by Baire's theorem the first property cannot hold.
\end{remark}

\section{One translation}\label{s:one}

\begin{proof}[Proof of Theorem~\textup{\ref{t:dynamics}}]
The first statement follows from Theorem~\ref{t:sequences} with \(a_m=ma\). So let \(P\) have no divisor \(\langle a,\zeta\rangle-c\), and let \(T=T_a\). In particular \(n\ge2\).

\emph{A dense set of solutions that decay in both directions.} Let \(s(\zeta)=\langle a,\zeta\rangle\). The points of \(Z_l'\) at which the differential of \(s\) on \(Z_l'\) is \(0\) form an algebraic subset of \(Z_l'\), and \(s\) is constant on each of its finitely many connected components. So by Lemma~\ref{l:values} there is a point \(\zeta_l\in Z_l'\) with \(s(\zeta_l)\in\RR\) at which this differential is not \(0\). Near \(\zeta_l\) the function \(s\) is the first of \(n-1\) holomorphic coordinates \((s,z)\) on \(Z_l'\); we write \(\zeta=\zeta(s,z)\). Since \(dP_l(\zeta_l)\) is not a multiple of \(a\), there is a vector \(e_l\in\CC^n\) with \(\langle a,e_l\rangle=0\) and \(\partial_{e_l}P_l\ne0\) near \(\zeta_l\). Let \(X_0\) be the span of all functions
\begin{equation}\label{e:wavepacket}
f(x)=\langle x,e_l\rangle^j\int_\RR\gamma(s)\,e^{i\langle x,\zeta(s,z)\rangle}\,ds\qquad(1\le l\le r,\ 0\le j<k_l) ,
\end{equation}
where \(z\) is near \(z(\zeta_l)\) and \(\gamma\) is a test function on \(\RR\) with support near \(s(\zeta_l)\). By \eqref{e:conjugate} these are solutions of \(P(D)u=0\), because all derivatives of \(P\) of order less than \(k_l\) vanish on \(Z_l'\). Since \(\langle a,e_l\rangle=0\), we have for \(m\in\ZZ\)
\[
f(x+ma)=\langle x,e_l\rangle^j\int_\RR\gamma(s)\,e^{ims}\,e^{i\langle x,\zeta(s,z)\rangle}\,ds ,
\]
and partial integrations show that the functions \(f(\,\cdot\,+ma)\) with all their derivatives are \(O(|m|^{-M})\) for \(|m|\to\infty\) and every \(M\), uniformly on compact sets. Moreover \(X_0\) is invariant under \(T\) and its inverse.

\emph{\(X_0\) is dense in \(N_P(\Omega)\).} For let \(\nu\in\cE'(\Omega)\) vanish on \(X_0\). Since \(\gamma\) is arbitrary, \(\nu(\langle x,e_l\rangle^je^{i\langle x,\zeta(s,z)\rangle})=(-i)^j(\partial_{e_l}^jF_\nu)(\zeta(s,z))\) is \(0\) for real \(s\) near \(s(\zeta_l)\) and \(z\) near \(z(\zeta_l)\). This function is holomorphic in \(s\), and so it is \(0\) for complex \(s\) too. By Lemma~\ref{l:order}(b) \(F_\nu/P\) is holomorphic near \(\zeta_l\), and by Lemma~\ref{l:division} \(\nu\) vanishes on \(N_P(\Omega)\).

\emph{Conclusion.} For \(f,f'\in X_0\) we have \(f+T^{-m}f'\to f\) and \(T^m(f+T^{-m}f')=T^mf+f'\to f'\) for \(m\to\infty\). So \(T\) is mixing, and hence hypercyclic. For \(f\in X_0\) and \(m\ge1\) the series \(f_m=\sum_{j\in\ZZ}T^{jm}f\) converges, \(T^mf_m=f_m\), and \(f_m\to f\) for \(m\to\infty\). So the periodic points are dense. Finally, the series \(\sum_{m\ge1}T^mf\) and \(\sum_{m\ge1}T^{-m}f\) converge absolutely for every continuous seminorm. The functions in \(X_0\) are real analytic, so they are determined by their restrictions to \(\Omega\), and \(T^{-1}\) is a map of \(X_0\) into itself. This is the hypothesis of the criterion for frequent hypercyclicity of Bayart and Grivaux \cite{BaGr06} in the form of Bonilla and Grosse-Erdmann \cite[Theorem~2.1]{BoGE07}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{t:convolution}}]
Let \(\Phi\) have the constant value \(\lambda\) on \(Z_1\), and let \(P=P_1Q\). Then \((\Phi-\lambda)/P_1\) is an entire function, and by \cite[Theorem~7.3.2]{HorI} \(\mu-\lambda\delta_0=P_1(-D)\varrho\) with \(\varrho\in\cE'(\RR^n)\). For \(u\in N_P\) the function \(w=Q(D)u\) satisfies \(P_1(D)w=0\), and so \(Q(D)Tu=Tw=\lambda w\). Hence \((Q(D)T^mu)(0)=\lambda^m(Q(D)u)(0)\) for all \(m\). The map \(v\mapsto(Q(D)v)(0)\) from \(N_P\) to \(\CC\) is continuous and surjective, and the numbers \(\lambda^mc\) with a fixed \(c\in\CC\) are not dense in \(\CC\). So \(T\) is not hypercyclic.

Now suppose that \(\Phi\) is not constant on any of the sets \(Z_l\). In particular \(n\ge2\). \emph{There is a point \(\zeta_l\in Z_l'\) with \(|\Phi(\zeta_l)|=1\) at which the differential of \(\Phi\) on \(Z_l'\) is not \(0\).} A function that is holomorphic near \(Z_l\) and bounded on \(Z_l\) is constant on \(Z_l\). For we can take coordinates in which \(P_l\) is a polynomial in \(\zeta_n\) with constant leading coefficient. The elementary symmetric functions of the values of the function at the zeros \(\zeta_n\) of \(P_l(\zeta',\,\cdot\,)\) are bounded entire functions of \(\zeta'\in\CC^{n-1}\), and so they are constant. Hence the function has only finitely many values on the connected set \(Z_l\). (This argument is due to Stout, see \cite[p.~908]{Pet08}.) We apply this to \(\Phi\), and to \(1/\Phi\) if \(\Phi\) has no zeros on \(Z_l\), and we see that \(|\Phi|\) has values less than \(1\) and values greater than \(1\) on \(Z_l\). The points of \(Z_l'\) at which the differential of \(\Phi\) on \(Z_l'\) is not \(0\) are dense in \(Z_l\), and they form a connected set, because the others are a proper analytic subset of the connected manifold \(Z_l'\). So \(|\Phi|=1\) at one of them.

Near \(\zeta_l\) there are holomorphic coordinates \((s,t,z)\) of \(\CC^n\) with \(s=\Phi(\zeta)\) and \(t=P_l(\zeta)\); we write \(\zeta=\zeta(s,t,z)\). Let
\[
f_j(x;s,z)=\partial_t^j\,e^{i\langle x,\zeta(s,t,z)\rangle}\big|_{t=0}\qquad(0\le j<k_l) .
\]
We apply \(\partial_t^j\) to the equations \(P(D)e^{i\langle x,\zeta\rangle}=P(\zeta)e^{i\langle x,\zeta\rangle}\) and \(Te^{i\langle x,\zeta\rangle}=\Phi(\zeta)e^{i\langle x,\zeta\rangle}\) for \(\zeta=\zeta(s,t,z)\). Since \(P(\zeta(s,t,z))\) is divisible by \(t^{k_l}\) and \(\Phi(\zeta(s,t,z))=s\), we get \(P(D)f_j=0\) and \(Tf_j=sf_j\). So in place of \eqref{e:wavepacket} we take the span \(X_0\) of all functions
\[
f(x)=\int_\RR\gamma(\tau)\,f_j(x;e^{i\tau},z)\,d\tau\qquad(1\le l\le r,\ 0\le j<k_l) ,
\]
where \(z\) is near \(z(\zeta_l)\) and \(\gamma\) is a test function with support near a number \(\tau_l\) with \(e^{i\tau_l}=\Phi(\zeta_l)\). We choose the supports so small that the points \(e^{i\tau}\) that occur do not cover the unit circle. For such a function \(T^mf\) is the integral with \(e^{im\tau}\gamma(\tau)\) in place of \(\gamma(\tau)\). \emph{There is a linear map \(S\) of \(X_0\) into itself for which \(Sf\) is the integral with \(e^{-i\tau}\gamma(\tau)\).} For let a sum of such functions be \(0\), and let \(h(\tau)\) be the sum of the integrands for a fixed \(x\). This is a smooth function on the unit circle that vanishes on an arc. If we apply \(T^m\), then we see that \(\int e^{im\tau}h(\tau)\,d\tau=0\) for all \(m\ge0\). So \(h\) is the boundary value of a holomorphic function in the unit disc, and since it vanishes on an arc, \(h=0\). Hence \(S\) is well defined. We have \(TSf=f\), and \(T^mf\) and \(S^mf\) with all their derivatives are \(O(m^{-M})\) for every \(M\), uniformly on compact sets.

If \(\nu\in\cE'(\RR^n)\) vanishes on \(X_0\), then \(\partial_t^jF_\nu(\zeta(s,t,z))|_{t=0}=0\) for \(|s|=1\) near \(\Phi(\zeta_l)\), hence for all \(s\) near \(\Phi(\zeta_l)\). So \(F_\nu(\zeta(s,t,z))=O(t^{k_l})\), \(F_\nu/P\) is holomorphic near \(\zeta_l\), and \(\nu\) vanishes on \(N_P\) by Lemma~\ref{l:division}. Hence \(X_0\) is dense in \(N_P\). The end of the proof is the same as for Theorem~\ref{t:dynamics}, with \(S\) in place of \(T^{-1}\).
\end{proof}

\section{Growth}

In this section we prove Theorems~\ref{t:growth} and~\ref{t:frequent}. Let \(T=T_a\) and \(N_P=N_P(\RR^n)\).

\subsection{Solutions with a weight at infinity}

\begin{lemma}\label{l:weight}
Let \(w\) be a continuous function from \(\RR^n\) to \((0,\infty)\) for which \(w(x\pm a)/w(x)\) is bounded, and let \(E\) be the Fr\'echet space of all \(u\in N_P\) with \(\sup_x|\partial^\alpha u(x)|/w(x)<\infty\) for all \(\alpha\). Let \(X\subseteq E\) be a linear subspace with \(TX\subseteq X\) that is separable in the topology of \(E\) and dense in \(N_P\), and let \(E_0\) be its closure in \(E\). If \(T\) is hypercyclic on \(E_0\), then there is a hypercyclic vector \(u\) of \(T\) on \(N_P\) with \(|u(x)|\le w(x)\) for all \(x\). The same is true for frequently hypercyclic vectors.
\end{lemma}

\begin{proof}
The inclusion \(E_0\to N_P\) is continuous and has a dense image. So for every nonempty open set \(V\subseteq N_P\) the set \(V\cap E_0\) is open and not empty in \(E_0\). Hence a hypercyclic or frequently hypercyclic vector of \(T\) on \(E_0\) has the same property on \(N_P\). So have its multiples by numbers that are not \(0\), and one of them satisfies the estimate.
\end{proof}

The spaces \(X\) to which we apply the lemma are separable in \(E\), because they are spanned by a countable set or by the image of a separable metric space under a continuous map. In the theorems we can replace \(\varphi\) by the smaller function \(r\mapsto\inf_{s\ge0}\varphi(s)e^{|r-s|}\). It is positive, and if \(\varphi(r)/r^M\to\infty\) for some \(M\ge0\), then the new function has this property too, because the infimum over \(s\ge r/2\) is at least \(\inf_{s\ge r/2}\varphi(s)\), and the infimum over \(s\le r/2\) is at least \(e^{r/2}\min\varphi\). So we may assume that \(\varphi(r)\le e^{|r-s|}\varphi(s)\) for all \(r,s\ge0\). Then the functions \(w(x)=(1+|x|)^Me^{C|x|}\varphi(|x|)\) with \(M,C\ge0\) satisfy the hypothesis of Lemma~\ref{l:weight}.

\subsection{Factors of real type}

\begin{proof}[Proof of Theorem~\textup{\ref{t:growth}(a)}]
We may assume that the polynomials \(P_l\) have real coefficients. Let \(\xi\in\RR^n\) be a zero of \(P_l\) with \(dP_l(\xi)\ne0\). Near \(\xi\) the real zeros of \(P_l\) form a real analytic hypersurface \(S\subset\RR^n\), and \(Z_l\) is a complex manifold there. In suitable holomorphic coordinates of \(Z_l\) the points of \(S\) are the points with real coordinates. So a holomorphic function on \(Z_l\) near \(\xi\) that vanishes on \(S\) is \(0\). Near \(\xi\) neither the product of the \(P_j\) with \(j\ne l\) nor the differential of \(\langle a,\zeta\rangle\) on \(Z_l\) vanishes identically, because \(Z_l\) is irreducible and \(\langle a,\zeta\rangle\) is not constant on it. Hence \(S\) contains points of \(Z_l'\), as close to \(\xi\) as we want, at which this differential is not \(0\), and we may assume that \(\xi\) is such a point. Let \(\xi_l=\xi\), \(S_l=S\), and let \(e_l\in\RR^n\) be a vector with \(\langle a,e_l\rangle=0\) and \(\partial_{e_l}P_l\ne0\) near \(\xi_l\). Let \(X_1\) be the span of all functions
\begin{equation}\label{e:realwave}
f(x)=\langle x,e_l\rangle^j\int_{S_l}\gamma(\xi)\,e^{i\langle x,\xi\rangle}\,d\sigma(\xi)\qquad(1\le l\le r,\ 0\le j<k_l) ,
\end{equation}
where \(\sigma\) is the surface measure and \(\gamma\) a test function on \(S_l\) with support near \(\xi_l\). As in the last section we see that these are solutions, that \(X_1\) is dense in \(N_P\) and invariant under \(T\) and \(T^{-1}\), and that \(T^mf\to0\) in \(C^\infty(\RR^n)\) for \(|m|\to\infty\). For \(f\in X_1\) and every \(\alpha\) there is a number \(C\) with
\begin{equation}\label{e:allm}
|\partial^\alpha f(x+ma)|\le C\,(1+|x|)^{k-1}\qquad(x\in\RR^n,\ m\in\ZZ) ,
\end{equation}
because \(\langle x+ma,e_l\rangle=\langle x,e_l\rangle\).

Let \(\varphi(r)\to\infty\) for \(r\to\infty\), and let \(E\) be the space of Lemma~\ref{l:weight} with \(w(x)=(1+|x|)^{k-1}\varphi(|x|)\). By \eqref{e:allm} \(X_1\) is a separable subspace of \(E\). For \(f\in X_1\) we have \(T^mf\to0\) in \(E\) for \(|m|\to\infty\): the quotient \(|\partial^\alpha f(x+ma)|/w(x)\) is at most \(C/\varphi(|x|)\), and on compact sets it tends to \(0\) uniformly. As in the proof of Theorem~\ref{t:dynamics} it follows that \(T\) is mixing on the closure of \(X_1\) in \(E\), and so it is hypercyclic there. Lemma~\ref{l:weight} gives the assertion.
\end{proof}

\begin{remark}\label{r:multiple}
For \(k\ge2\) the power \(k-1\) in (a) is the best one for some polynomials, but not for all. It is the best one if \(P=(\langle b,\zeta\rangle-c)^k\) with a unit vector \(b\in\RR^n\) and \(c\in\RR\). The solutions are then \(u(x)=e^{ic\langle x,b\rangle}\sum_{j<k}\langle x,b\rangle^jg_j(x')\), where \(x'\) is the projection of \(x\) to \(b^\perp\). If \(|u(x)|\le M(1+|x|)^{k-1}\), then \(|g_{k-1}|\le M\), and \(u\) is not hypercyclic. Now let \(P(\zeta)=(1-\zeta_1^2-\dots-\zeta_n^2)^k\), that is \((\Delta+1)^ku=0\), and let
\[
\sigma=\max\Bigl(0,\,k-1-\frac{n-1}2\Bigr) .
\]
The integrals over \(S_l\) are then \(O(|x|^{-(n-1)/2})\), and \(|\langle x,e_l\rangle|=|\langle x+ma,e_l\rangle|\le|e_l||x+ma|\). So \eqref{e:allm} is true with \(\sigma\) in place of \(k-1\), and as in the proof of (a) there are hypercyclic vectors with \(|u(x)|\le(1+|x|)^\sigma\varphi(|x|)\) if \(\varphi(r)\to\infty\). For example, solutions of \((\Delta+1)^2u=0\) in \(\RR^n\) with dense translates can grow arbitrarily slowly if \(n\ge3\). If \(\sigma>0\), then there is none with \(|u(x)|\le M(1+|x|)^\sigma\). For by Pizzetti's formula the mean value of \(u\) over the sphere with radius \(r\) and centre \(y\) is \(\sum_{j<k}a_j(r)((\Delta+1)^ju)(y)\), where \(a_j(r)=O(r^{j-(n-1)/2})\) and \(a_{k-1}(r)=\alpha r^\sigma(\cos(r-r_0)+O(1/r))\) with \(\alpha\ne0\) do not depend on \(u\) and \(y\). If we divide by \(r^\sigma\) and let \(r\to\infty\), then we see that \((\Delta+1)^{k-1}u\) is bounded, and so \(u\) is not hypercyclic. In general the power \(\max(0,k-1-\kappa/2)\) is enough if for every \(l\) at least \(\kappa\) principal curvatures of the hypersurface of the real zeros of \(P_l\) are different from \(0\) at some point where \(dP_l\ne0\).
\end{remark}

\subsection{Polynomial solutions}

For \(\zeta\in\CC^n\) let \(\mathcal Q_\zeta\) be the space of all polynomials \(q\) for which \(q(x)e^{i\langle x,\zeta\rangle}\) is a solution of \(P(D)u=0\). By \eqref{e:conjugate} this is the kernel of \(P(\zeta+D)\) in \(\CC[x]\). Let \(A=\langle a,\partial\rangle\).

\begin{lemma}\label{l:surjective}
\(A\) maps \(\mathcal Q_\zeta\) onto \(\mathcal Q_\zeta\).
\end{lemma}

\begin{proof}
We take coordinates with \(A=|a|\partial_1\). Let \(q\in\mathcal Q_\zeta\), and let \(q_0\) be a polynomial with \(Aq_0=q\). For \(\varrho=P(\zeta+D)q_0\) we have \(A\varrho=P(\zeta+D)q=0\). So \(\varrho\) is a polynomial in \(x_2,\dots,x_n\). The polynomial \(P(\zeta+(0,\eta))\) in \(\eta\in\CC^{n-1}\) is not \(0\), because otherwise \(P\) would be divisible by \(\langle a,\,\cdot\,\rangle-\langle a,\zeta\rangle\). A differential operator with constant coefficients that is not \(0\) maps the space of polynomials onto itself. So there is a polynomial \(q'\) in \(x_2,\dots,x_n\) with \(P(\zeta+D)q'=-\varrho\), and \(q_0+q'\in\mathcal Q_\zeta\) is mapped to \(q\).
\end{proof}

We choose points \(\zeta_l\in Z_l\), \(1\le l\le r\), for which \(\langle a,\zeta_l\rangle\) is real. Let \(V\) be the space of all sums \(\sum_\zeta q_\zeta(x)e^{i\langle x,\zeta\rangle}\) with \(q_\zeta\in\mathcal Q_\zeta\), where \(\zeta\) runs through the set \(\{\zeta_1,\dots,\zeta_r\}\). By Proposition~\ref{p:dense} \(V\) is dense in \(N_P\). The next lemma is known in linear dynamics, see \cite[Lemma~2.11]{Shk08}; we give a short proof.

\begin{lemma}\label{l:correct}
Let \(v,f\in V\). There are functions \(v_m\in V\), \(m=1,2,\dots\), with \(v_m\to0\) and \(T^m(v+v_m)\to f\) for \(m\to\infty\), such that all \(v_m\) and \(T^m(v+v_m)\) belong to one subspace of \(V\) of finite dimension.
\end{lemma}

\begin{proof}
We can treat every \(\zeta\in\{\zeta_1,\dots,\zeta_r\}\) separately. So let \(v=qe^{i\langle x,\zeta\rangle}\) and \(f=pe^{i\langle x,\zeta\rangle}\). On \(\CC[x]\) the translation by \(ma\) is \(e^{mA}\). So for polynomials \(g\)
\[
T^m\bigl(g\,e^{i\langle x,\zeta\rangle}\bigr)=\omega^m\,(e^{mA}g)\,e^{i\langle x,\zeta\rangle},\qquad\omega=e^{i\langle a,\zeta\rangle},\quad|\omega|=1 .
\]
Let \(N\ge1\) be an integer with \(A^Nq=A^Np=0\). By Lemma~\ref{l:surjective} there are \(q_0=q,q_1,\dots,q_N\) and \(p_0=p,p_1,\dots,p_N\) in \(\mathcal Q_\zeta\) with \(Aq_k=q_{k-1}\) and \(Ap_k=p_{k-1}\) for \(k\ge1\). We have
\[
e^{mA}\,m^{-k}q_k=\sum_{j=0}^{k-1}\frac{m^{j-k}}{j!}\,q_{k-j}+\sum_{j=0}^{N-1}\frac{m^j}{(k+j)!}\,A^jq ,
\]
and the first sum is \(O(1/m)\). The same is true for \(p\). \emph{The matrix \((1/(k+j)!)\) with \(1\le k\le N\) and \(0\le j\le N-1\) is invertible.} For let \(\sum_j\lambda_j/(k+j)!=0\) for \(1\le k\le N\). Then \(\sum_j\lambda_j(k+j+1)(k+j+2)\cdots(k+N-1)\) is a polynomial in \(k\) of degree at most \(N-1\) with \(N\) zeros. So it is \(0\). For \(k=-(N-1)\) only the term with \(j=N-1\) is not \(0\), and so \(\lambda_{N-1}=0\); then \(k=-(N-2)\) gives \(\lambda_{N-2}=0\), and so on. Hence there are numbers \(b_k\) and \(b_k'\) with
\[
\sum_{k=1}^N\frac{b_k}{(k+j)!}=-\frac1{j!}\quad(0\le j<N),\qquad\sum_{k=1}^N\frac{b_k'}{(k+j)!}=\begin{cases}1&(j=0)\\0&(0<j<N) .\end{cases}
\]
It follows that \(e^{mA}\bigl(q+\sum_kb_km^{-k}q_k\bigr)=O(1/m)\) and \(e^{mA}\sum_kb_k'm^{-k}p_k=p+O(1/m)\). So
\[
v_m=\sum_{k=1}^Nm^{-k}\bigl(b_kq_k+\omega^{-m}b_k'p_k\bigr)\,e^{i\langle x,\zeta\rangle}
\]
has the required properties.
\end{proof}

\begin{proposition}\label{p:slow}
Let \(C_0=\max_l|\im\zeta_l|\), and let \(\varphi(r)/r^M\to\infty\) for \(r\to\infty\) and all \(M\). There is a hypercyclic vector \(u\) of \(T\) with \(|u(x)|\le\varphi(|x|)\,e^{C_0|x|}\) for all \(x\in\RR^n\).
\end{proposition}

\begin{proof}
Let \(E\) be the space of Lemma~\ref{l:weight} with \(w(x)=\varphi(|x|)\,e^{C_0|x|}\). It contains \(V\), because \(\varphi(r)\ge c(1+r)^M\) for every \(M\) with some \(c>0\). On a space of finite dimension there is only one vector space topology that is separated. So \(v_m\to0\) and \(T^m(v+v_m)\to f\) in Lemma~\ref{l:correct} hold in \(E\) too. Hence \(T\) is mixing on the closure of \(V\) in \(E\), and so it is hypercyclic there. Lemma~\ref{l:weight} gives the assertion.
\end{proof}

In the situation of Theorem~\ref{t:growth}(b) we can take \(\zeta_l\in\RR^n\), and the first statement there follows with \(C_0=0\). In (c) we can choose the \(\zeta_l\) by Lemma~\ref{l:values}, and with \(\varphi(r)=e^r\) we get the first statement in (c).

\subsection{Lower bounds for the growth}

Let \(P_1\) be an irreducible factor of \(P\) and \(P=P_1Q\). The image \(Q(D)N_P\) is the space of all \(w\in C^\infty(\RR^n)\) with \(P_1(D)w=0\), since \(Q(D)\) maps \(C^\infty(\RR^n)\) onto itself. So if \(u\) is a hypercyclic vector, then the translates of \(w=Q(D)u\) are dense in \(N_{P_1}\).

\begin{proof}[End of the proof of \textup{(b)}]
Let \(P_1\) be a factor that is not of real type, and suppose that \(|u(x)|\le M(1+|x|)^M\). Then \(w=Q(D)u\in\cS'(\RR^n)\) and \(P_1\hat w=0\). So \(\hat w\) is a distribution of finite order with support in the set of the zeros of \(P_1\) in \(\RR^n\). \emph{There is a polynomial \(p\) that vanishes on this set and is not divisible by \(P_1\).} If \(P_1\) is not a constant multiple of a real polynomial, let \(p\) be the polynomial with the complex conjugate coefficients. It has the same degree and the same zeros in \(\RR^n\) as \(P_1\), and if it were \(cP_1\), then \(|c|=1\) and a constant multiple of \(P_1\) would be real. If \(P_1\) is real, then its gradient vanishes at all its zeros in \(\RR^n\), and we take for \(p\) a partial derivative of \(P_1\) that is not \(0\). For a large integer \(k'\) the function \(p^{k'}\) vanishes of so high an order on \(\supp\hat w\) that \(p^{k'}\hat w=0\) \cite[Theorem~2.3.3]{HorI}. So \(p(D)^{k'}w=0\), and the same is true for all limits of translates of \(w\), hence for all elements of \(N_{P_1}\). If \(P_1(\zeta)=0\), then \(e^{i\langle x,\zeta\rangle}\in N_{P_1}\), and so \(p(\zeta)=0\). Since \(P_1\) is irreducible, it divides \(p\). This is a contradiction.
\end{proof}

\begin{proof}[End of the proof of \textup{(c)}]
Let \(P_1\) be a factor without zeros in \(\RR^n\), and suppose that \(|u(x)|\le Me^{|x|^s}\) with \(0<s<1\). We show that \(Q(D)u=0\). Then \(Q(D)v=0\) for all \(v\in N_P\), which is not true. Let \(s<s'<1\), and let \(\psi\in C_c^\infty(\RR^n)\) be a function of the Gevrey class of order \(1/s'\) with \(\psi(0)=1\). Since \(1/P_1\) is real analytic on \(\RR^n\), the function \(\psi/P_1\) belongs to this class too. So the inverse Fourier transforms \(g\) of \(\psi\) and \(E\) of \(\psi/P_1\) and all their derivatives are \(O(e^{-c|x|^{s'}})\) with some \(c>0\), and \(P_1(D)E=g\). For test functions \(\vartheta\) we have \(\int u\,P(-D)\vartheta\,dy=0\). By means of cut-off functions \(\chi(y/R)\), \(R\to\infty\), we see that this is true for \(\vartheta(y)=E(x-y)\) too, because \(ue^{-c|y|^{s'}}\) is integrable. So
\[
0=u*P(D)E=u*Q(D)g=Q(D)(u*g) .
\]
For \(R\ge1\) the same is true for \(\psi(\xi/R)\) in place of \(\psi\), and then \(g\) is replaced by \(g_R(x)=R^ng(Rx)\). Since \(\int g\,dx=1\), we have \(u*g_R\to u\) for \(R\to\infty\), uniformly on compact sets. So \(Q(D)u=0\).
\end{proof}

\begin{remark}\label{r:strong}
If \(P\) has an irreducible factor \(P_1\) that is not of real type, then \(r^{-M}\max_{|x|\le r}|u(x)|\to\infty\) for \(r\to\infty\) for every \(M\) and every hypercyclic vector \(u\), which is more than (b) says. For suppose that \(r_j\to\infty\) and \(|u(x)|\le Cr_j^M\) for \(|x|\le r_j\). Let \(p\) be the polynomial in the proof of (b), and let \(N>M+n\) be an integer. If \(k'\) is large, then by {\L}ojasiewicz's inequality \(p^{k'}/P_1\) is a function in \(C^N(\RR^n)\) whose derivatives of order at most \(N\) have polynomial growth. Let \(\psi\in C_c^\infty(\RR^n)\), \(\psi(0)=1\), and let \(g_R\) and \(G_R\) be the inverse Fourier transforms of \(\psi(\xi/R)\) and \(\psi(\xi/R)p(\xi)^{k'}/P_1(\xi)\). Then \(P_1(D)G_R=p(D)^{k'}g_R\), and there is a number \(B\) with \(|\partial^\alpha G_R(x)|\le BR^B(1+|x|)^{-N}\) for \(R\ge1\) and all \(\alpha\) whose order is at most the degree of \(P\). Let \(\chi\in C_c^\infty(\RR^n)\) with \(\chi(x)=1\) for \(|x|\le\frac12\) and \(\chi(x)=0\) for \(|x|\ge1\), and let \(u_j(x)=\chi(x/r_j)u(x)\). In the equation
\[
\int u(y)\,P(-D_y)\bigl(\chi(y/r_j)\,G_R(x-y)\bigr)\,dy=0
\]
the terms with derivatives of \(\chi(y/r_j)\) vanish for \(|y|<r_j/2\). So on every compact set \(Q(D)p(D)^{k'}(u_j*g_R)\) is at most \(B'R^Br_j^{M+n-N}\). We take \(R=r_j^\eta\) with a small number \(\eta>0\). Then this bound tends to \(0\) for \(j\to\infty\), and \(u_j*g_R\to u\) uniformly on compact sets, because \(g_R(x)=R^ng_1(Rx)\) with a rapidly decreasing function \(g_1\). So \(p(D)^{k'}Q(D)u=0\), and we get a contradiction as in the proof of (b).
\end{remark}

\begin{remark}\label{r:exponential}
Let \(P_1\) be a factor without zeros in \(\RR^n\), and let \(\delta\) be the infimum of \(|\im\zeta|\) on the set of its zeros. If \(\delta>0\), for instance if \(P_1\) is hypoelliptic, then exponential growth is necessary: there is no hypercyclic vector with \(|u(x)|\le Me^{c|x|}\) and \(c<\delta\). For in the last proof we can take \(\psi(\xi)=e^{-|\xi|^2}\). If \(c<c'<\delta\), then \(1/P_1\) is holomorphic and bounded for \(|\im\zeta|\le c'\), and if we move the integration to \(\RR^n+ic'x/|x|\), then we see that \(E\) and \(g\) with all derivatives are \(O(e^{-c'|x|})\). For \(\Delta u-u=0\) we have \(\delta=1\), and Proposition~\ref{p:slow} gives hypercyclic vectors with \(|u(x)|\le\varphi(|x|)e^{|x|}\) if \(\varphi(r)/r^M\to\infty\) for all \(M\). For \(\delta=0\) this is not true in general. An example is \(P(\zeta)=\zeta_1(\zeta_2+i)-1\) with \(a=(0,1)\): this polynomial has no zeros in \(\RR^2\), but it has the zeros \((1/(t+i),t)\) with \(t\in\RR\), and by Proposition~\ref{p:slow} there is for every \(\eps>0\) a hypercyclic vector with \(|u(x)|\le Me^{\eps|x|}\).
\end{remark}

\subsection{Frequently hypercyclic solutions}

\begin{proof}[Proof of Theorem~\textup{\ref{t:frequent}(a)}]
Let \(\zeta^0\) be a zero of \(P_l\) as in the hypothesis, and let \(s(\zeta)=\langle a,\zeta\rangle\). \emph{Arbitrarily close to \(\zeta^0\) there are points \(\zeta_l\in Z_l'\) with \(s(\zeta_l)\in\RR\) at which the differential of \(s\) on \(Z_l'\) is not \(0\).} For the other points of \(Z_l\) form, together with the points where \(s(\zeta)=s(\zeta^0)\), an analytic subset \(Y\) of \(Z_l\) without interior points. So there is a holomorphic map \(\beta\) of a disc into \(Z_l\) with \(\beta(0)=\zeta^0\) and \(\beta(\tau)\notin Y\) for \(\tau\ne0\). The function \(s\circ\beta\) is not constant, and so it is an open map and has real values at points \(\tau\ne0\) that are arbitrarily close to \(0\).

We use the functions \eqref{e:wavepacket} for such points \(\zeta_l\), with \(\gamma\) and \(z\) so close to them that only \(\zeta(s,z)\) with \(|\im\zeta(s,z)|\le C_0+\eps/2\) occur. Two partial integrations show that for \(f\in X_0\) and every \(\alpha\) there is a number \(C\) with
\[
|\partial^\alpha f(x+ma)|\le\frac{C}{1+m^2}\,e^{(C_0+\eps)|x|}\qquad(x\in\RR^n,\ m\in\ZZ) .
\]
Let \(E\) be the space of Lemma~\ref{l:weight} with \(w(x)=e^{(C_0+\eps)|x|}\). For \(f\in X_0\) the series \(\sum_{m\ge1}T^mf\) and \(\sum_{m\ge1}T^{-m}f\) converge absolutely in \(E\). So by the criterion that we used for Theorem~\ref{t:dynamics} \(T\) is frequently hypercyclic on the closure of \(X_0\) in \(E\), and Lemma~\ref{l:weight} gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{t:frequent}(b)}]
Let \(\xi_l\), \(S_l\), \(e_l\) be as in the proof of Theorem~\ref{t:growth}(a), and let \(\gamma_l\) be a test function on \(S_l\) with \(\gamma_l(\xi_l)\ne0\) and with support near \(\xi_l\). \emph{First statement.} Let \(W_{l,j}\), \(1\le l\le r\), \(0\le j<k_l\), be independent complex white noises on \(S_l\) with the intensity \(\sigma\), and let
\[
u(x)=\sum_{l,j}\langle x,e_l\rangle^j\,U_{l,j}(x),\qquad U_{l,j}(x)=\int_{S_l}\gamma_l(\xi)\,e^{i\langle x,\xi\rangle}\,dW_{l,j}(\xi) .
\]
The \(U_{l,j}\) are independent Gaussian random functions on \(\RR^n\). Their laws are invariant under all translations, and they are smooth, since the covariance \(\int_{S_l}|\gamma_l|^2e^{i\langle x-y,\xi\rangle}d\sigma\) is smooth. So \(u\) is a random element of \(N_P\), and since \(\langle a,e_l\rangle=0\), its law \(\mathbf P\) is invariant under \(T\). \emph{\(T\) is mixing for \(\mathbf P\).} For \(\nu,\nu'\in\cE'(\RR^n)\) the expectation of \(\nu(T^mu)\nu'(u)\) is \(0\), and that of \(\nu(T^mu)\overline{\nu'(u)}\) is
\[
\sum_{l,j}\int_{S_l}e^{im\langle a,\xi\rangle}\,|\gamma_l|^2\,\partial_{e_l}^jF_\nu\;\overline{\partial_{e_l}^jF_{\nu'}}\,d\sigma .
\]
It tends to \(0\) for \(m\to\infty\), because \(\langle a,\,\cdot\,\rangle\) has no critical points on \(\supp\gamma_l\). For Gaussian laws this is enough. \emph{The support of \(\mathbf P\) is \(N_P\).} It is a closed linear subspace, since \(\mathbf P\) is Gaussian with the mean \(0\). If \(\nu\) vanishes on it, then the sum above with \(m=0\) and \(\nu'=\nu\) is \(0\). So for \(0\le j<k_l\) the function \(\partial_{e_l}^jF_\nu\) vanishes on \(S_l\) near \(\xi_l\), hence on \(Z_l\) near \(\xi_l\), and by Lemmas~\ref{l:order}(b) and~\ref{l:division} \(\nu\) vanishes on \(N_P\). Now Birkhoff's ergodic theorem, applied to the sets of a countable base of the topology, shows that almost every \(u\) is a frequently hypercyclic vector of \(T\).

By a theorem of Fernique there are numbers \(C,c>0\) such that the probability of \(\max_{|x-y|\le1}|U_{l,j}(x)|>t\) is at most \(Ce^{-ct^2}\) for all \(t>0\) and \(y\in\RR^n\). The ball \(|x|\le2^i\) is contained in a union of at most \(C'2^{ni}\) balls of radius \(1\). So by the lemma of Borel and Cantelli there is almost surely a number \(C''\) with \(|U_{l,j}(x)|\le C''(\log(2+|x|))^{1/2}\) for all \(x\) and all \(l,j\). Hence a multiple of \(u\) has the required property.

\emph{Second statement.} If \(P_l\) has a zero \(\xi\) as in the hypothesis, then we can choose \(\xi_l\) so close to it that three principal curvatures of \(S_l\) are not \(0\) near \(\xi_l\). Then the integral in \eqref{e:realwave} is \(O((1+|x|)^{-3/2})\), see \cite{Lit63}. If \(P_l\) has the degree one, then \(S_l\) is a part of a hyperplane \(\langle b,\xi\rangle=c\) with \(b\in\RR^n\), and the integral is \(O((1+|x'|)^{-2})\), where \(x'\) is the projection of \(x\) to \(b^\perp\); here \(a'\ne0\), because \(a\) is not a multiple of \(b\). In both cases the sums
\[
\sum_{m\in\ZZ}|\partial^\alpha f(x+ma)|\qquad(f\in X_1)
\]
converge uniformly on compact sets and are at most \(C(1+|x|)^{k-1}\). Let \(E\) be as in the proof of Theorem~\ref{t:growth}(a). Then \(\sup_x\sum_{|m|\ge M}|\partial^\alpha f(x+ma)|/w(x)\to0\) for \(M\to\infty\). So the series \(\sum_{m\ge1}T^mf\) and \(\sum_{m\ge1}T^{-m}f\) converge unconditionally in \(E\) for \(f\in X_1\). By the criterion that we used for Theorem~\ref{t:dynamics} \(T\) is frequently hypercyclic on the closure of \(X_1\) in \(E\), and Lemma~\ref{l:weight} gives the assertion.
\end{proof}

For (c) we need a lemma on entire functions of small exponential type: on most intervals of length \(2\) they are nearly constant.

\begin{lemma}\label{l:smalltype}
There is a number \(B_0\ge1\) with the following property. Let \(R\ge1\) and \(0<\kappa\le\eta\le1\), and let \(\psi\) be a holomorphic function in the disc \(|z|<8R\) with \(|\psi|\le e^{\kappa R}\) and with \(|\psi(z_0)|\ge e^{-\kappa R}\) for some \(z_0\) with \(|z_0|\le R\). Then for all integers \(m\in[-R,R]\) except for at most \(B_0\kappa R/\eta\) of them
\[
|\psi(m+s)-\psi(m)|\le\eta\,|\psi(m)|\qquad(-1\le s\le1) .
\]
\end{lemma}

\begin{proof}
Here \(B\) denotes different absolute constants. By Jensen's formula for discs with the centre \(z_0\) the function \(\psi\) has at most \(B\kappa R\) zeros with \(|z|\le5R\). Let \(\varrho\in[4R,5R]\) be a number such that there are no zeros with \(|z|=\varrho\), let \(z_1,\dots,z_K\) be the zeros with \(|z|<\varrho\), and let \(b(z)=\prod_i\varrho(z-z_i)/(\varrho^2-\bar z_iz)\). Then \(|b|=1\) for \(|z|=\varrho\), and \(\psi=be^g\) with a holomorphic function \(g\). By the maximum principle \(\re g\le\kappa R\) for \(|z|\le\varrho\), and \(\re g(z_0)\ge-\kappa R\), because \(|b(z_0)|\le1\). So \(\kappa R-\re g\) is a harmonic function that is not negative and at most \(2\kappa R\) at \(z_0\), and by Harnack's inequality \(|g'|\le B\kappa\) for \(|z|\le2R\). Hence
\[
\Bigl|\frac{\psi'(z)}{\psi(z)}-q(z)\Bigr|\le B\kappa\quad(|z|\le2R),\qquad q(z)=\sum_{i=1}^K\frac1{z-z_i} ,
\]
because the derivatives of \(\log(\varrho^2-\bar z_iz)\) are at most \(1/(2R)\).

We have \(\sum_m|m-z_i|^{-2}\le B\) if the sum is taken over the integers \(m\) with \(|m-z_i|\ge3\). So there are at most \(BK/\eta\) integers \(m\) for which \(|m-z_i|<3\) for some \(i\) or \(\sum_i|m-z_i|^{-2}>\eta\). For all other \(m\) the function \(q\), and every sum of some of its terms, changes by at most \(B\eta\) in the disc \(|z-m|\le\frac32\).

Let \(q_-\) be the sum of the \(K_-\) terms of \(q\) with \(\im z_i\le0\), and suppose that \(K_->0\). The function \(p=-q_-\) maps the half plane \(\im z>0\) into itself. \emph{The set of all \(t\in\RR\) with \(|p(t+i)|\ge\eta\) has at most the measure \(4K_-/\eta\)} (Kolmogorov). For \(\im\zeta>0\) let \(h(\zeta)=1-\theta/\pi\), where \(\theta\) is the angle under which the interval \([-\eta,\eta]\) is seen from \(\zeta\). This is a positive harmonic function with \(h(\zeta)\ge\frac12\) for \(|\zeta|\ge\eta\), and \(h(\zeta)=2\im\zeta/(\pi\eta)+O(|\zeta|^2)\) for \(\zeta\to0\). The function \(h\circ p\) is harmonic and bounded, and \(p(iy)=iK_-/y+O(y^{-2})\) for \(y\to\infty\). From Poisson's formula for the half plane \(\im z>1\) we get \(\int_\RR h(p(t+i))\,dt\le\lim_{y\to\infty}\pi y\,h(p(iy))=2K_-/\eta\), and this proves the assertion. So except for at most \(4K_-/\eta\) integers \(m\) there is a \(t\in[m-\frac12,m+\frac12]\) with \(|q_-(t+i)|<\eta\). The point \(t+i\) lies in the disc \(|z-m|\le\frac32\). In the same way we treat the other terms of \(q\), with the points \(t-i\). Hence \(|q|\le B\eta\) and \(|\psi'/\psi|\le B\eta\) on \([m-1,m+1]\) for all integers \(m\in[-R,R]\) except for at most \(BK/\eta\le B\kappa R/\eta\) of them. If we use this for \(\eta/B\) in place of \(\eta\) with a large number \(B\), we get the lemma for \(\kappa\le\eta/B\). For \(\kappa>\eta/B\) it is trivial, because there are at most \(3R\) integers in \([-R,R]\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{t:frequent}(c)}]
Let \(P=P_1Q\) and \(\ell(\zeta)=\langle a,\zeta\rangle\), and let \(F=\{c_1,\dots,c_N\}\) with \(N\ge1\) different numbers. Let \(u\) be a frequently hypercyclic vector of \(T\), and suppose that there are \(r_j\to\infty\) and \(\eps_j\to0\) with \(|u(x)|\le e^{\eps_jr_j}\) for \(|x|\le r_j\).

\emph{A solution that comes close to \(e^{i\lambda s}\) on the line \(\RR a\).} If \(\lambda\) is real and \(|\lambda|\) is large, then
\begin{equation}\label{e:distance}
\max_{|s|\le1}\Bigl|e^{i\lambda s}-\sum_k\alpha_ke^{ic_ks}\Bigr|\ge\tfrac34\qquad(\alpha_1,\dots,\alpha_N\in\CC) .
\end{equation}
For the square of the left side is at least \(\frac12\int_{-1}^1|e^{i\lambda s}-\sum_k\alpha_ke^{ic_ks}|^2ds\), and the infimum of this integral over all \(\alpha_k\) tends to \(2\) for \(|\lambda|\to\infty\), because the functions \(e^{i\lambda s}\) converge weakly to \(0\) in \(L^2([-1,1])\). By Lemma~\ref{l:values} there is a zero \(\zeta^1\) of \(P_1\) for which \(\lambda=\ell(\zeta^1)\) is real and satisfies \eqref{e:distance}. Let \(\varrho\in C_c^\infty(\RR^n)\) with \(\varrho(y)=0\) for \(|y|\ge1\) and \(\int\varrho(y)e^{-i\langle y,\zeta^1\rangle}dy=1\), and let \(w=u*Q(D)\varrho\). Then \(P_1(D)w=u*P(D)\varrho=0\), and for every \(\alpha\) there is a number \(C\) with
\begin{equation}\label{e:wbound}
|\partial^\alpha w(x)|\le C\,e^{\eps_jr_j}\qquad(|x|\le r_j-1) .
\end{equation}
Since \(Q(D)\) maps \(C^\infty(\RR^n)\) onto itself, there is a function \(v\) with \(Q(D)v=e^{i\langle x,\zeta^1\rangle}\). It belongs to \(N_P\), and \(v*Q(D)\varrho=e^{i\langle x,\zeta^1\rangle}\). If \(T^mu\) is close to \(v\) on a large ball, then \(T^mw=(T^mu)*Q(D)\varrho\) is close to \(e^{i\langle x,\zeta^1\rangle}\) for \(|x|\le|a|\). So the set \(A\) of all \(m\ge1\) with
\begin{equation}\label{e:visits}
\bigl|w((m+s)a)-e^{i\lambda s}\bigr|\le\tfrac14\qquad(|s|\le1)
\end{equation}
has positive lower density. We take a number \(d>0\) such that for large \(R\) at least \(dR\) elements of \(A\) are at most \(R-1\).

\emph{A tube in \(\CC^n\).} Let \(0<\eps<1\) be so small that the discs in \(\CC\) with the centres \(c_k\) and the radius \(\eps\) are disjoint. By hypothesis there is a \(\delta>0\) with \(\delta|a|<\eps/4\) such that every zero \(\zeta\) of \(P_1\) with \(|\im\zeta|<2\delta\) satisfies \(|\ell(\zeta)-c_k|<\eps/2\) for some \(k\). Let \(U=\{\zeta\in\CC^n:|\im\zeta|<\delta\}\), and let \(\chi_k(\zeta)=\chi^0((\ell(\zeta)-c_k)/\eps)\), where \(\chi^0\in C_c^\infty(\CC)\) is \(1\) for \(|t|\le\frac34\) and \(0\) for \(|t|\ge1\). If \(\zeta\in U\) and \(|\ell(\zeta)-c_k|\ge3\eps/4\) for all \(k\), then \(\zeta\) has at least the distance \(\delta\) from all zeros of \(P_1\), and so \(|P_1|\) has a positive lower bound on the set of these \(\zeta\). For if \(q\) is the principal part of \(P_1\) and \(\theta\) a unit vector with \(q(\theta)\ne0\), then \(t\mapsto P_1(\zeta+t\theta)\) has the leading coefficient \(q(\theta)\) and only zeros with \(|t|\ge\delta\). For \(z\in\CC\) let \(M_k(z)\) be the supremum of \(|e^{iz\ell(\zeta)}|\) over all \(\zeta\in U\) with \(|\ell(\zeta)-c_k|\le\eps\). Then
\[
|e^{-ic_kz}|\,M_k(z)\le e^{\eps|z|}\quad(z\in\CC),\qquad M_k(z)\le e^{\delta|a||z|}\quad(z\in\RR) .
\]
The forms \(f_{z,k}=e^{iz\ell}\,\bar\partial\chi_k/P_1\) are smooth and closed in \(U\), and \(|f_{z,k}|\le CM_k(z)\). Here and below the numbers \(C\) do not depend on \(z\) and \(j\). By \cite[Theorem~4.4.2]{HorSCV} with the plurisubharmonic function \((n+1)\log(1+|\zeta|^2)\) there are functions \(h_{z,k}\) in the convex set \(U\) with \(\bar\partial h_{z,k}=f_{z,k}\) and
\[
\int_U\frac{|h_{z,k}|^2}{(1+|\zeta|^2)^{n+3}}\,dV\le\int_U\frac{|f_{z,k}|^2}{(1+|\zeta|^2)^{n+1}}\,dV\le C\,M_k(z)^2 .
\]
We take the solution for which the integral on the left is as small as possible. It depends linearly on \(f_{z,k}\), and so it is a holomorphic function of \(z\) with values in a Hilbert space. The functions
\[
G_{z,k}=\chi_k\,e^{iz\ell}-P_1h_{z,k},\qquad H_z=\frac{(1-\sum_k\chi_k)\,e^{iz\ell}}{P_1}+\sum_kh_{z,k}
\]
are holomorphic in \(U\), and \(e^{iz\ell}=\sum_kG_{z,k}+P_1H_z\). From the mean values over balls with radius \(\delta/2\) we get, with a number \(B\) that depends only on \(n\) and the degree of \(P_1\),
\begin{equation}\label{e:GH}
\begin{split}
|G_{z,k}(\xi)|&\le C\,(1+|\xi|)^B\,M_k(z)\qquad(z\in\CC,\ \xi\in\RR^n),\\
|H_z(\zeta)|&\le C\,(1+|\zeta|)^B\,e^{\delta|a||z|}\qquad(z\in\RR,\ |\im\zeta|\le\delta/2) .
\end{split}
\end{equation}

\emph{Entire functions of small type.} Let \(\chi\in C_c^\infty(\RR^n)\) with \(\chi(x)=1\) for \(|x|\le\frac12\) and \(\chi(x)=0\) for \(|x|\ge\frac34\), and let \(w_j(x)=\chi(x/r_j)w(x)\) and \(g_j=P_1(D)w_j\). For the Fourier transforms we have \(\hat g_j=P_1\hat w_j\). Hence for \(z\in\RR\)
\[
(2\pi)^nw_j(za)=\int\hat w_j(\xi)\,e^{iz\ell(\xi)}\,d\xi=\sum_k\int\hat w_j(\xi)\,G_{z,k}(\xi)\,d\xi+\int\hat g_j(\xi)\,H_z(\xi)\,d\xi .
\]
By \eqref{e:wbound} and partial integrations \(|\hat w_j(\xi)|\le C(1+|\xi|)^{-B-n-1}r_j^ne^{\eps_jr_j}\). So
\[
\psi_{j,k}(z)=(2\pi)^{-n}e^{-ic_kz}\int\hat w_j(\xi)\,G_{z,k}(\xi)\,d\xi\qquad(z\in\CC)
\]
are entire functions with
\begin{equation}\label{e:Gamma}
|\psi_{j,k}(z)|\le C\,r_j^n\,e^{\eps_jr_j+\eps|z|}\qquad(z\in\CC) .
\end{equation}
The integral with \(H_z\) is small for real \(z\) with \(|za|\le r_j/8\). For \(g_j(x)=0\) if \(|x|<r_j/2\). By a partition of unity we write \(g_j\) as a sum of a fixed number of functions \(g_{j,\nu}\), such that there are unit vectors \(\eta_\nu\) with \(\langle x,\eta_\nu\rangle\ge\frac45|x|\) on the support of \(g_{j,\nu}\), and we move the integration to \(\RR^n-\frac i2\delta\eta_\nu\). By \eqref{e:wbound} and partial integrations
\[
\bigl|\hat g_{j,\nu}\bigl(\xi-\tfrac i2\delta\eta_\nu\bigr)\bigr|\le C\,(1+|\xi|)^{-B-n-1}\,r_j^n\,e^{\eps_jr_j-\delta r_j/5} .
\]
So the integral is at most \(Cr_j^ne^{(\eps_j-3\delta/40)r_j}\), and for large \(j\)
\begin{equation}\label{e:sum}
\Bigl|w(za)-\sum_ke^{ic_kz}\,\psi_{j,k}(z)\Bigr|\le\tfrac1{16}\qquad(z\in\RR,\ |za|\le r_j/8) .
\end{equation}

\emph{End of the proof.} There is a number \(\beta\in(0,1]\) with \(\max_{|s|\le1}|\sum_k\alpha_ke^{ic_ks}|\ge\beta\max_k|\alpha_k|\) for all \(\alpha_k\in\CC\). Let \(\eta=\beta/(16N)\), \(R_j=r_j/(9|a|)\) and \(\kappa=9\eps\), and suppose that \(\kappa\le\eta\). By \eqref{e:Gamma} we have \(|\psi_{j,k}(z)|\le e^{\kappa R_j}\) for \(|z|<8R_j\) if \(j\) is large. If \(|\psi_{j,k}(z)|<e^{-\kappa R_j}\) for all \(z\) with \(|z|\le R_j\), then we replace \(\psi_{j,k}\) by \(0\). After this \eqref{e:sum} is still true for \(|z|\le R_j\) and large \(j\) with \(\frac18\) in place of \(\frac1{16}\). To the other functions \(\psi_{j,k}\) we apply Lemma~\ref{l:smalltype}. So for all integers \(m\in[1,R_j-1]\) except for at most \(NB_0\kappa R_j/\eta\) of them we have \(|\psi_{j,k}(m+s)-\psi_{j,k}(m)|\le\eta|\psi_{j,k}(m)|\) for \(|s|\le1\) and all \(k\). Suppose that such a number \(m\) belongs to \(A\). Let \(\alpha_k=e^{ic_km}\psi_{j,k}(m)\) and \(\alpha=\max_k|\alpha_k|\). By \eqref{e:visits} and \eqref{e:sum}
\[
\Bigl|e^{i\lambda s}-\sum_k\alpha_ke^{ic_ks}\Bigr|\le\tfrac14+\tfrac18+N\eta\alpha=\tfrac38+\tfrac1{16}\beta\alpha\qquad(|s|\le1) .
\]
It follows that \(\beta\alpha\le\frac{11}8+\frac1{16}\beta\alpha\), and so \(\beta\alpha<2\), and the right side is at most \(\frac12\). This contradicts \eqref{e:distance}. So for large \(j\) at most \(NB_0\kappa R_j/\eta\) elements of \(A\) are at most \(R_j-1\), and hence \(d\le9NB_0\eps/\eta\). The numbers \(d\), \(N\), \(B_0\) and \(\eta\) do not depend on \(\eps\), and \(\eps\) can be arbitrarily small. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{t:frequent}(d)}]
The values of \(\langle a,\,\cdot\,\rangle\) on the zeros of \(P_l\) in \(\RR^n\) form an infinite semi-algebraic subset of \(\RR\). So they contain an open interval, and there are an open interval \(I_l\) and a real analytic map \(\xi_l:I_l\to\RR^n\) with \(P_l(\xi_l(s))=0\) and \(\langle a,\xi_l(s)\rangle=s\), see \cite[Theorems~A.2.2 and~A.2.8]{HorII}. Let \(\mathcal Q_\zeta^N\) be the space of all \(q\in\mathcal Q_\zeta\) of degree at most \(N\). It is the kernel of a matrix that is a polynomial in \(\zeta\). So for \(\zeta=\xi_l(s)\) its dimension is constant for all \(s\in I_l\) outside of a discrete set \(D_{l,N}\), and near every \(s_0\in I_l\setminus D_{l,N}\) every element of \(\mathcal Q_\zeta^N\) with \(\zeta=\xi_l(s_0)\) is the value for \(s=s_0\) of an analytic function \(s\mapsto q_s\) with \(q_s\in\mathcal Q_\zeta^N\) for \(\zeta=\xi_l(s)\). Let \(X\) be the span of all functions
\[
f(x)=\int_\RR\gamma(s)\,q_s(x)\,e^{i\langle x,\xi_l(s)\rangle}\,ds
\]
with \(1\le l\le r\), \(N\ge0\), such functions \(q_s\), and test functions \(\gamma\) with support in the interval in which \(q_s\) is defined. These are solutions. Since
\[
f(x+ma)=\int_\RR\gamma(s)\,q_s(x+ma)\,e^{ims}\,e^{i\langle x,\xi_l(s)\rangle}\,ds\qquad(m\in\ZZ) ,
\]
\(X\) is invariant under \(T\) and \(T^{-1}\), and \(N+2\) partial integrations show that for every \(\alpha\) there is a number \(C\) with
\[
|\partial^\alpha f(x+ma)|\le\frac{C}{1+m^2}\,(1+|x|)^{2N+2}\qquad(x\in\RR^n,\ m\in\ZZ) .
\]
\emph{\(X\) is dense in \(N_P\).} For let \(\nu\in\cE'(\RR^n)\) vanish on \(X\). We choose a point \(s_l\in I_l\) that belongs to none of the sets \(D_{l,N}\), \(N=0,1,2,\dots\), and we set \(\zeta_l=\xi_l(s_l)\). Since \(\gamma\) is arbitrary, \(\nu\) vanishes on \(q\,e^{i\langle x,\zeta_l\rangle}\) for all \(q\in\mathcal Q_{\zeta_l}\). By Lemmas~\ref{l:order}(a) and~\ref{l:division} \(\nu\) vanishes on \(N_P\).

Let \(E\) be the space of Lemma~\ref{l:weight} with \(w(x)=\varphi(|x|)\). For \(f\in X\) the series \(\sum_{m\ge1}T^mf\) and \(\sum_{m\ge1}T^{-m}f\) converge absolutely in \(E\). By the criterion that we used for Theorem~\ref{t:dynamics} \(T\) is frequently hypercyclic on the closure of \(X\) in \(E\), and Lemma~\ref{l:weight} gives the assertion.
\end{proof}

\begin{remark}\label{r:harmonic}
For harmonic functions on \(\RR^n\), \(n\ge2\), (c) can also be derived from the theorem of Blasco, Bonilla and Grosse-Erdmann for entire functions. Let \(a_0=a/|a|\). In Poisson's formula for the ball with radius \(2r\) and for \(x=za_0\) with real \(z\) the kernel is a multiple of \((4r^2-z^2)|za_0-y|^{-n}\), where \(|y|=2r\) and \(|za_0-y|^2=(z-2re^{i\alpha})(z-2re^{-i\alpha})\) with \(\langle a_0,y\rangle=2r\cos\alpha\). So a harmonic function \(u\) has a holomorphic extension \(h(z)=u(za_0)\) with \(\max_{|z|\le r}|h(z)|\le C\max_{|x|\le2r}|u(x)|\), where \(C\) depends only on \(n\). The map \(u\mapsto h\) from the harmonic functions to the entire functions on \(\CC\) is continuous, and it takes \(T_a\) to the translation by \(|a|\). It is surjective, because for an entire function \(h\) the mean value of \(h(\langle x,a_0\rangle+i\langle x,\omega\rangle)\) over all unit vectors \(\omega\perp a\) is a harmonic function. So if \(u\) is frequently hypercyclic, then \(h\) has at least exponential growth by \cite[Theorem~3.1(b)]{BBGE10}.
\end{remark}

\section{Where the results come from}\label{s:origin}

The results of this paper were found by Claude Opus 5.6 (Anthropic) at effort max, in three runs.

On 28 December 2026 the run that wrote the chapter on the approximation of solutions in \cite{OCC} proved the criterion for the multiples \(ma\) of one vector and \(\Omega=\RR^n\) \cite[Section~2.5]{OCC}. A second run, which checked the chapter, derived it again and found that the corollaries in \cite{KaNi10} need the condition on \(P\). Neither of them knew the paper \cite{Pet08}. On 3 January 2027 the first run proved Theorem~\ref{t:sequences}, the last two properties in Theorem~\ref{t:dynamics} and Theorem~\ref{t:growth}, and wrote this paper. A third run, which read it, found that the criterion for one translation is due to Petersson. It proved Theorem~\ref{t:convolution}, Theorem~\ref{t:frequent}(a), Theorem~\ref{t:frequent}(b) for polynomials without multiple factors, Theorem~\ref{t:frequent}(c) for harmonic functions, and the statements in Remarks~\ref{r:mixing}, \ref{r:multiple}, \ref{r:strong} and~\ref{r:exponential}. The first run derived all this again, proved Theorem~\ref{t:frequent}(a) and~(b) in the form given here and~(c) for hypoelliptic factors whose real zeros lie in one hyperplane \(\langle a,\xi\rangle=c\), and found the short proofs with Lemma~\ref{l:weight}. The third run read this again and proved Theorem~\ref{t:frequent}(c) and~(d) in the form given here, with Lemma~\ref{l:smalltype}, and the first run derived these proofs again.

What goes beyond the literature in this paper has not yet been reviewed and understood in full by a human reader.

\end{document}